\documentclass[11pt]{article}
\usepackage[a4paper,margin=2.5cm]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{booktabs}
\usepackage[colorlinks=true,linkcolor=black,citecolor=black,urlcolor=black]{hyperref}
\newtheorem{theorem}{Theorem}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\theoremstyle{remark}

\newcommand{\E}{\mathbb E}
\newcommand{\R}{\mathbb R}
\newcommand{\T}{{}^{\top}}
\newcommand{\ts}{{\tau_s}}
\newcommand{\tte}{{\tau_t}}
\newcommand{\one}{\mathbf 1}
\DeclareMathOperator{\softmax}{softmax}
\DeclareMathOperator{\tr}{tr}
\DeclareMathOperator{\Cov}{Cov}
\DeclareMathOperator{\diag}{diag}

\title{Collapse and Hysteresis in the Teacher Temperature\\of DINO-Type Self-Distillation}
\author{Sebastian Senge, Independent Researcher}
\date{}

\begin{document}
\maketitle

\begin{abstract}
In DINO-type self-distillation a student head is trained to match a teacher head whose output is sharpened by a lower temperature $\tau_t$ and centred. If the teacher temperature is too high from the start, the output collapses to the uniform distribution, but it is known that a higher temperature can be used if it is reached by a warm-up. We analyse this collapse for a linear head with $K$ prototypes on fixed features. The uniform state is linearly unstable if and only if $\tau_t<\rho_1\tau_s$, where $\tau_s$ is the student temperature and $\rho_1$ is the largest eigenvalue of the whitened cross-view second moment of the features, for every $K\ge2$. For whitened Gaussian views that are not perfectly correlated and $K=2$ we describe the global dynamics: above the threshold every trajectory collapses, and below it, if the largest eigenvalue is simple, almost every trajectory converges to a head that uses only the most invariant direction. For $K\ge5$ the picture changes. For Gaussian views with an isotropic cross-view moment the head follows a gradient flow, and there is a window of teacher temperatures above the threshold in which the uniform state is stable but heads from an open set never collapse. Whether a head survives then depends on the history of the teacher temperature. In this setting an exponential moving average (EMA) teacher of any rate has the same equilibria with the same number of unstable directions. Stochastic gradient training on Gaussian views and on frozen features of a random ResNet-18 for CIFAR-10 shows the threshold and the hysteresis: a head that was first trained at a low teacher temperature stays non-uniform at temperatures at which a head started near the uniform state collapses. The main statements are proved in Lean 4.
\end{abstract}

\section{Introduction}

In DINO-type self-distillation \cite{dino} a student and a teacher map two views of an image to distributions over $K$ prototypes. The teacher output is sharpened by a temperature $\tte<\ts$ and centred, and the student is trained by cross-entropy to match it, without a gradient through the teacher. Two kinds of collapse are reported in \cite{dino}: a uniform output, and one prototype that takes all inputs. Sharpening counters the first and centring the second. With $\ts=0.1$ it is reported in \cite{dino} that training collapses to the uniform output for constant teacher temperatures above $0.06$, but not if the temperature starts from a smaller value and is increased during the first epochs. In practice it is warmed up from $0.04$ to $0.07$.

We ask where the boundary is and whether it depends on the history of the teacher temperature. We study a linear head on features that are held fixed. This leaves out the backbone, but it allows exact answers, and it shows that the head alone can make the boundary depend on the history.

\paragraph{Results.} Let $\rho_1$ be the largest eigenvalue of the whitened cross-view second moment of the features, which is the top canonical correlation of the two views if no negative eigenvalue is larger in modulus.
\begin{itemize}
\item \emph{Threshold.} For every $K\ge2$ the uniform state is linearly unstable if and only if $\tte<\rho_1\ts$ (Theorem \ref{thm:threshold}). Without centring the mean direction of the features is unstable as well, for every $\tte<\ts$ if the mean is large enough (Proposition \ref{prop:centre}).
\item \emph{Two prototypes.} For whitened Gaussian views with $\rho_1<1$ the flow has a closed form, and we describe its global behaviour on both sides of the threshold (Theorem \ref{thm:two}).
\item \emph{Hysteresis.} For Gaussian views, $K\ge5$ and an isotropic cross-view moment there is a window of temperatures above the threshold in which the uniform state is stable and an open set of heads never collapses (Theorem \ref{thm:hyst}).
\item \emph{EMA teacher.} If $\E[z\mid z']=\rho z'$ for the features $z,z'$ of the two views, then at every equilibrium an EMA teacher of any rate leaves the number of unstable directions unchanged (Theorem \ref{thm:ema}).
\item \emph{Training.} In stochastic gradient training the window is visible for $K=16$ and $K=256$, on Gaussian views and on features of CIFAR-10 images (Section \ref{sec:train}).
\end{itemize}

\paragraph{Previous work.} Related critical points appear in \cite{yang}, from a zero crossing of the loss Hessian of a passive Gaussian mixture probe on an evolving encoder, and in \cite{costa}, from a linear stability analysis per mode of joint-embedding predictive training. The linear threshold $\tte=\rho_1\ts$, independent of the teacher rate, is derived independently in the public notes \cite{dutta}, together with a stability condition that couples the momenta of the centre and of the teacher, which we do not treat. These notes also describe a hysteresis of the warm-up. They attribute it to the features, whose correlation $\rho_1$ grows during training, and leave open whether there is a window with two stable states. Here the features are fixed, so the window we find has a different cause. Redundant prototypes in trained DINO-type models are reported in \cite{govindarajan}, and centring is derived from a constraint on the teacher distribution in \cite{kittler}. To our knowledge the global analysis for $K=2$, the window with two outcomes for $K\ge5$ on fixed features, and the count for EMA teachers are new.

\section{Setting}\label{sec:setting}

Let $z,z'\in\R^d$ be the features of two views of one input with $\E z=\E z'=0$, $\Sigma=\E zz\T=\E z'z'\T$ positive definite and $R=\E z'z\T=\E zz'\T$ symmetric, as for views drawn in the same way. The head is $W\in\R^{K\times d}$ with rows $w_k$. The student output is $p_s(z)=\softmax(Wz/\ts)$ and the teacher output is $p_t(z')=\softmax((\bar Wz'-c)/\tte)$, where $c$ is the mean teacher logit, which is 0 here because $\E z'=0$. The loss is
\[
L(W;\bar W)=-\E\sum_kp_{t,k}(z')\log p_{s,k}(z).
\]
The teacher is held fixed in the gradient, and the head follows $\dot W=-\nabla_WL(W;\bar W)$, with $\bar W=W$ (instantaneous teacher) or $\dot{\bar W}=\eta(W-\bar W)$ (EMA teacher of rate $\eta>0$). Explicitly,
\begin{equation}\label{eq:flow}
\dot W=\frac1\ts\E\bigl[(p_t(z')-p_s(z))z\T\bigr].
\end{equation}
Adding a common vector to all rows of $W$ changes no output. Let $P=I-\one\one\T/K$. The \emph{uniform state} is the set $PW=0$, and a head is \emph{centred} if $PW=W$. Put
\[
\rho_1=\max_{v\ne0}\frac{v\T Rv}{v\T\Sigma v}\le1 .
\]
Features are \emph{whitened} if $\Sigma=I$. Then we write $\rho_1\ge\rho_2\ge\dots$ for the eigenvalues of $R$ and $e_1,e_2,\dots$ for orthonormal eigenvectors. For $K=2$ we use $w=(w_1-w_2)/2$. The sum $w_1+w_2$ is constant along the flow, because the gradient of the cross-entropy with respect to the logits sums to zero.

\section{The threshold}

\begin{theorem}\label{thm:threshold}
Let $K\ge2$. With an instantaneous teacher, the linearization of \eqref{eq:flow} at the uniform state has a positive eigenvalue on centred heads if and only if $\tte<\rho_1\ts$, and only negative ones if and only if $\tte>\rho_1\ts$. For whitened features and an EMA teacher of any rate $\eta>0$, the uniform state is linearly unstable if and only if $\tte<\rho_1\ts$.
\end{theorem}
\begin{proof}
At the uniform state the derivative of the softmax is $P/K$, and it is bounded everywhere. So by dominated convergence, with finite second moments, to first order
\[
\dot W=\frac1{K\ts}P\Bigl(\bar W\frac R\tte-W\frac\Sigma\ts\Bigr).
\]
For $\bar W=W$ each row of a centred head is multiplied by the symmetric matrix $A=R/\tte-\Sigma/\ts$, and $v\T Av>0$ if and only if $v\T Rv/v\T\Sigma v>\tte/\ts$. So $A$ has a positive eigenvalue if and only if $\rho_1>\tte/\ts$, and only negative ones if and only if $\rho_1<\tte/\ts$. For whitened features and an EMA teacher the components of $(W,\bar W)$ along an eigenvector of $R$ with eigenvalue $\rho$ obey the matrix
\[
\begin{pmatrix}-a/\ts&a\rho/\tte\\\eta&-\eta\end{pmatrix},\qquad a=\frac1{K\ts}.
\]
Its trace is negative and its determinant is $a\eta(1/\ts-\rho/\tte)$, so it has an eigenvalue with positive real part if and only if $\rho>\tte/\ts$.
\end{proof}

Without sharpening, $\tte=\ts$, the uniform state is never unstable, since $\rho_1\le1$.

\begin{proposition}[Centring]\label{prop:centre}
Let $z=m+\xi$ and $z'=m+\xi'$ with $m\neq0$, $\Cov\xi=\Cov\xi'=I$ and $\E\xi'\xi\T=R$ symmetric with largest eigenvalue $\rho_1$, and consider an instantaneous teacher.
\begin{itemize}
\item[(a)] Without centring, $c=0$, the quadratic form of the linearization at the uniform state is positive in the direction $\hat m=m/|m|$ if and only if $(\hat m\T R\hat m+|m|^2)/(1+|m|^2)>\tte/\ts$. In that case the uniform state is unstable. For every $\tte<\ts$ this holds if $|m|$ is large enough.
\item[(b)] If the teacher logits are centred, the uniform state is unstable if and only if $\tte<\tilde\rho_1\ts$, where $\tilde\rho_1$ is the largest eigenvalue of $(I+mm\T)^{-1/2}R(I+mm\T)^{-1/2}$. If $\rho_1\ge0$, then $\tilde\rho_1\le\rho_1$, and for $\rho_1>0$ equality holds if and only if $m$ is orthogonal to some eigenvector of $R$ with eigenvalue $\rho_1$. If the student input is centred as well, the condition is $\tte<\rho_1\ts$.
\end{itemize}
\end{proposition}
\begin{proof}
The second moments are $I+mm\T$ and $R+mm\T$. Without centring the matrix $A$ is $(R+mm\T)/\tte-(I+mm\T)/\ts$, which gives (a). With $c$ the mean teacher logit, the teacher sees $\bar W\xi'$, and $\E\xi'z\T=R$. So the matrix is $R/\tte-(I+mm\T)/\ts$, and the boundary is $\tilde\rho_1$ as in the proof of Theorem \ref{thm:threshold}. If $v\T Rv\ge0$, then $v\T Rv/(|v|^2+(m\cdot v)^2)\le v\T Rv/|v|^2$. So $\tilde\rho_1\le\rho_1$ for $\rho_1\ge0$, and for $\rho_1>0$ equality needs a maximizer $v$ with $m\cdot v=0$ and $Rv=\rho_1v$. If the student input is centred, its second moment is $I$.
\end{proof}

\section{Two prototypes}

Let $\sigma(x)=1/(1+e^{-x})$, let $G$ be a standard normal variable, and put $\varphi(b)=\E\sigma'(bG)$ and $\psi(b)=b\varphi(b)$.

\begin{theorem}\label{thm:two}
Let $(z,z')$ be jointly Gaussian and whitened, $\rho_1<1$, $K=2$, with an instantaneous teacher. The flow \eqref{eq:flow} is
\begin{equation}\label{eq:closed}
\dot w=\frac2\ts\Bigl[\frac1\tte\varphi\Bigl(\frac{2|w|}\tte\Bigr)Rw-\frac1\ts\varphi\Bigl(\frac{2|w|}\ts\Bigr)w\Bigr].
\end{equation}
\begin{itemize}
\item[(a)] If $\tte\ge\rho_1\ts$, every trajectory converges to the uniform state $w=0$.
\item[(b)] If $\tte<\rho_1\ts$ and $\rho_1>\rho_2$, the fixed points on the axis of $e_1$ other than 0 are $\pm r^*e_1$, where $r^*$ is the unique positive root of $\rho_1\psi(2r/\tte)=\psi(2r/\ts)$. Every trajectory with $w(0)\cdot e_1\ne0$ converges to $r^*e_1$ or $-r^*e_1$, according to the sign of $w(0)\cdot e_1$.
\item[(c)] With an EMA teacher the fixed points are the same, and in the situation of (b) the points $\pm r^*e_1$ are linearly stable for every rate $\eta>0$.
\end{itemize}
\end{theorem}

So the head ends on the most invariant direction alone, even if several eigenvalues of $R$ exceed $\tte/\ts$.

\begin{lemma}\label{lem:psi}
The function $\varphi$ is strictly decreasing on $[0,\infty)$ with $\varphi(0)=\frac14$, $\psi$ is strictly increasing, and $\psi(b)\to1/\sqrt{2\pi}$ as $b\to\infty$. For $\kappa>1$ the function $b\mapsto\psi(\kappa b)/\psi(b)$ is strictly decreasing on $(0,\infty)$, with limits $\kappa$ at 0 and 1 at $\infty$.
\end{lemma}
\begin{proof}
As $\sigma'$ is even and strictly decreasing on $[0,\infty)$, $\varphi$ is strictly decreasing. With the standard normal density $\gamma$ we have $\psi(b)=\int\sigma'(u)\gamma(u/b)\,du$, which increases strictly in $b$ to $\gamma(0)=1/\sqrt{2\pi}$. Substituting $u=e^y$ on each half-line,
\[
\psi(e^x)=\int f(y)\,k(y-x)\,dy,\qquad f(y)=2e^y\sigma'(e^y),\quad k(t)=\frac{1}{\sqrt{2\pi}}\exp(-e^{2t}/2).
\]
The kernel $k$ is log-concave. With $u=e^y$,
\[
(\log f)''=-u\bigl(\tanh(u/2)+\tfrac u2\operatorname{sech}^2(u/2)\bigr)<0 ,
\]
so $f$ is log-concave. A convolution of log-concave functions is log-concave by the Pr\'ekopa theorem \cite{prekopa}, so $x\mapsto\log\psi(e^x)$ is concave. It is real-analytic and not affine, since its slope tends to 1 for $x\to-\infty$ and to 0 for $x\to\infty$. So its second derivative has isolated zeros only, and the function is strictly concave. Hence $\log\psi(e^{x+\log\kappa})-\log\psi(e^x)$ is strictly decreasing in $x$. The limits follow from $\psi(b)\sim b/4$ at 0 and from the limit of $\psi$ at $\infty$.
\end{proof}

\begin{proof}[Proof of Theorem \ref{thm:two}]
For $K=2$ the first output is $\sigma(2w\cdot z/\tau)$, so $\dot w=\frac1\ts\E[(\sigma(2w\cdot z'/\tte)-\sigma(2w\cdot z/\ts))z]$. Gaussian integration by parts gives $\E[z\,g(w\cdot z')]=Rw\,\E g'(w\cdot z')$ and $\E[z\,g(w\cdot z)]=w\,\E g'(w\cdot z)$, and $w\cdot z$ and $w\cdot z'$ have the law $N(0,|w|^2)$. This is \eqref{eq:closed}. Write $w=ru$ with $|u|=1$ and $q=u\T Ru$. Then
\[
\dot u=\alpha(r)(Ru-qu),\qquad\dot r=r(\alpha(r)q-\beta(r)),\qquad\alpha(r)=\frac{2\varphi(2r/\tte)}{\ts\tte},\quad\beta(r)=\frac{2\varphi(2r/\ts)}{\ts^2}.
\]
So $\dot r<0$ if and only if $q\,\psi(2r/\tte)<\psi(2r/\ts)$. Put $\kappa=\ts/\tte$ and $b=2r/\ts$.

\emph{(a)} Here $\rho_1\kappa\le1$. If $\rho_1\le0$, then $q\le0$ and $\dot r\le-r\beta(r)<0$ for $r>0$, so $r\to0$. Let $\rho_1>0$. For $\kappa>1$ we have $\psi(\kappa b)<\kappa\psi(b)$, since $\varphi$ decreases, and so $\rho_1\psi(\kappa b)<\psi(b)$. For $\kappa\le1$ we have $\rho_1\psi(\kappa b)\le\rho_1\psi(b)<\psi(b)$. In both cases $\dot r\le r(\alpha(r)\rho_1-\beta(r))<0$ for all $r>0$. The bound is an autonomous equation in $r$ with the only zero $r=0$, so $r\to0$.

\emph{(b)} By Lemma \ref{lem:psi} the function $\rho_1\psi(\kappa b)/\psi(b)$ decreases strictly from $\rho_1\kappa>1$ to $\rho_1<1$. So $r^*$ exists and is unique, and on the axis of $e_1$ we have $\dot r>0$ below and $\dot r<0$ above it. In general $q\le\rho_1$, so $\dot r<0$ for $r>r^*$ and $r$ stays bounded. Then $\alpha(r)$ is bounded below by a positive constant. The direction follows the flow of the Rayleigh quotient with this positive speed, so $u\to\pm e_1$ with the sign of $w(0)\cdot e_1$, and $q\to\rho_1$. The equation for $r$ is asymptotically autonomous, and since $\kappa\rho_1>1$ the origin repels as soon as $q$ is close to $\rho_1$. Hence $r\to r^*$.

\emph{(c)} For $\bar W\ne W$ the formula \eqref{eq:closed} holds with the first term evaluated at $\bar w$. Fixed points satisfy $w=\bar w$. Put $f_t(r)=\frac12\psi(2r/\tte)$ and $f_s(r)=\frac12\psi(2r/\ts)$. On the axis of $e_1$ the linearization at $r^*$ is
\[
\begin{pmatrix}-\frac2\ts f_s'&\frac2\ts\rho_1f_t'\\\eta&-\eta\end{pmatrix}.
\]
Its trace is negative, and its determinant $\eta\frac2\ts(f_s'-\rho_1f_t')$ is positive. To see this let $\ell(x)=\log\psi(e^x)$ and $x=\log(2r^*/\ts)$. At the root $\rho_1f_t=f_s>0$, and the logarithmic derivatives of $f_t$ and $f_s$ with respect to $\log r$ are $\ell'(x+\log\kappa)$ and $\ell'(x)$. By the strict concavity in the proof of Lemma \ref{lem:psi} the first is smaller, so $\rho_1f_t'<f_s'$. In a transverse direction with eigenvalue $\rho_i$ the trace is negative and the determinant is $\eta\frac2\ts(\rho_1-\rho_i)f_t(r^*)/r^*>0$.
\end{proof}

\section{Hysteresis for five or more prototypes}\label{sec:hyst}

Let $g\sim N(0,I_d)$ and, for $\tau>0$,
\[
F_\tau(W)=\tau\,\E\log\sum_ke^{w_k\cdot g/\tau},\qquad\Phi(W)=\rho F_\tte(W)-F_\ts(W).
\]

\begin{theorem}\label{thm:hyst}
Let $(z,z')$ be jointly Gaussian and whitened with $R=\rho I$, $0<\rho<1$, and take an instantaneous teacher.
\begin{itemize}
\item[(a)] The flow \eqref{eq:flow} is the gradient flow $\dot W=\frac1\ts\nabla\Phi(W)$, and $\Phi(W)\to-\infty$ as $\|PW\|\to\infty$.
\item[(b)] If $\Phi(W_0)>\Phi(0)$, the trajectory from $W_0$ keeps a positive distance from the uniform state, and on centred heads its limit points are non-uniform critical points of $\Phi$.
\item[(c)] For every $K\ge5$ there is $\varepsilon>0$ such that for $\rho\ts<\tte<\rho\ts+\varepsilon$ the uniform state is linearly stable on centred heads, and the open set $\{\Phi>\Phi(0)\}$ is not empty.
\end{itemize}
For a general symmetric $R$, heads with all rows on the line through a unit eigenvector $e_1$ of $R$ stay there, and the flow on them is the gradient flow above with $d=1$ and $\rho$ the eigenvalue of $e_1$.
\end{theorem}

So for $K\ge5$ and teacher temperatures slightly above the threshold, a head that starts near the uniform state collapses, while a head that has reached $\{\Phi>\Phi(0)\}$, for example by training at a lower teacher temperature, does not. We do not prove that such training reaches this set; Section \ref{sec:train} shows it in runs.

\begin{lemma}\label{lem:fourth}
Let $C=WW\T$ with $C\one=0$. Then $F_\tau(W)=\tau f(C/\tau^2)$ with
\[
f(C)=\log K+\frac{\tr C}{2K}+\frac{q(C)}8+O(\|C\|^3),\qquad q(C)=\frac1K\sum_iC_{ii}^2-\frac{(\tr C)^2+2\|C\|_F^2}{K^2}.
\]
For $C=vv\T$ with $v=(1,0,\dots,0)\T-\one/K$ we have $q(C)=(K-1)(K^2-6K+6)/K^4$, which for integers $K\ge2$ is positive if and only if $K\ge5$.
\end{lemma}
\begin{proof}
The logits $x=Wg$ are Gaussian with covariance $C$. Write $\log\sum_ke^{x_k}=\log K+\sum_{n\ge1}\kappa_n(x)/n!$, where $\kappa_n(x)$ are the cumulants of $x_I$ with $I$ uniform on $\{1,\dots,K\}$. The terms with odd $n$ have mean 0. As $C\one=0$, the mean of the $x_k$ vanishes, $\kappa_2=\frac1K\sum_kx_k^2$ and $\kappa_4=\frac1K\sum_kx_k^4-3\kappa_2^2$. So $\E\kappa_2=\tr C/K$ and $\E\kappa_4=\frac3K\sum_iC_{ii}^2-\frac3{K^2}((\tr C)^2+2\|C\|_F^2)$, and $\frac3{24}=\frac18$. The remainder is the mean of a smooth function of $x$ whose Taylor expansion, apart from odd terms, starts at order 6, with derivatives of at most polynomial growth. For $C=vv\T$, $q=\frac1K\sum_iv_i^4-3|v|^4/K^2$ with $|v|^2=(K-1)/K$ and $\sum_iv_i^4=(K-1)((K-1)^3+1)/K^4=(K-1)(K^2-3K+3)/K^3$. This gives $(K-1)(K^2-3K+3-3(K-1))/K^4$. The quadratic $K^2-6K+6$ is negative for $K=2,3,4$ and positive for $K\ge5$.
\end{proof}

\begin{proof}[Proof of Theorem \ref{thm:hyst}]
\emph{(a)} We have $\E[z\mid z']=\rho z'$. So row $k$ of \eqref{eq:flow} is
\[
\frac1\ts\bigl(\rho\,\E[\softmax_k(Wg/\tte)g]-\E[\softmax_k(Wg/\ts)g]\bigr),
\]
and $\partial F_\tau/\partial w_k=\E[\softmax_k(Wg/\tau)g]$. Moreover $\max_kx_k\le\tau\log\sum_ke^{x_k/\tau}\le\max_kx_k+\tau\log K$, and a common shift of the logits by $w\cdot g$ has mean 0, so
\[
\Phi(W)\le(\rho-1)\,\E\max_k(PWg)_k+\rho\tte\log K .
\]
The function $W\mapsto\E\max_k(PWg)_k$ is homogeneous of degree 1, continuous and positive for $PW\ne0$, so it is at least $c\|PW\|$ with some $c>0$.

\emph{(b)} Along the flow $\Phi$ does not decrease, and it is constant on the uniform state. So $\Phi\ge\Phi(W_0)>\Phi(0)$ on the trajectory. By (a) the centred part of the trajectory is bounded, and by continuity of $\Phi$ it has a positive distance from the uniform state. By the LaSalle invariance principle its limit points are critical points with $\Phi\ge\Phi(W_0)$.

\emph{(c)} For $\tte>\rho\ts$ the uniform state is linearly stable by Theorem \ref{thm:threshold}. By Lemma \ref{lem:fourth}, for centred $W$
\[
\Phi(W)-\Phi(0)=\frac{\tr C}{2K}\Bigl(\frac\rho\tte-\frac1\ts\Bigr)+\frac{q(C)}8\Bigl(\frac\rho{\tte^3}-\frac1{\ts^3}\Bigr)+O(\|C\|^3),\qquad C=WW\T.
\]
At $\tte=\rho\ts$ the first bracket is 0 and the second is $\ts^{-3}(\rho^{-2}-1)>0$. Take heads with the rows $sv_ke_1$, $v$ as in the lemma, so that $C=s^2vv\T$. For $K\ge5$ the right side is positive for a small fixed $s>0$ at $\tte=\rho\ts$, and by continuity in $\tte$ also on an interval to the right of $\rho\ts$.

For the last statement let $w_k=v_ke_1$. The outputs depend on $z\cdot e_1$ and $z'\cdot e_1$ only, and $\E[z\mid z'\cdot e_1]=\rho(z'\cdot e_1)e_1$ with the eigenvalue $\rho$ of $e_1$. So every row of \eqref{eq:flow} is a multiple of $e_1$, and the flow is the one-dimensional problem with this $\rho$.
\end{proof}

\paragraph{Size of the window.} Table \ref{tab:window} gives the smallest value $c_K$ of $\rho\ts/\tte$, on a grid of width $0.005$, at which the family of heads with one prototype split off from the others contains a head with $\Phi>\Phi(0)$, for $\rho=0.8$, computed by quadrature. Heads outside this family, or stable heads with $\Phi\le\Phi(0)$, can extend the window.

\begin{table}[ht]
\centering
\begin{tabular}{lccccc}
\toprule
$K$ & 8 & 16 & 64 & 1024 & 65536\\
\midrule
$c_K$ & 0.990 & 0.955 & 0.905 & 0.855 & 0.830\\
$1/c_K$, teacher temperature in units of $\rho\ts$ & 1.010 & 1.047 & 1.104 & 1.169 & 1.204\\
\bottomrule
\end{tabular}
\caption{Hysteresis window for heads with one prototype split off, $\rho=0.8$. The second row is rounded down.}
\label{tab:window}
\end{table}

For $K\le4$ no head near the uniform state can play this role. We do not exclude a window that comes from distant heads.

\begin{proposition}\label{prop:small}
Let $2\le K\le4$. Then $q(C)<0$ for every covariance matrix $C\ne0$ with $C\one=0$. So in the setting of Theorem \ref{thm:hyst}, at $\tte=\rho\ts$ and for all larger $\tte$ close to it, there is a neighbourhood of the uniform state, the same for all these $\tte$, in which $\Phi<\Phi(0)$ outside the uniform state.
\end{proposition}
\begin{proof}
We have to show $K\sum_iC_{ii}^2<(\tr C)^2+2\|C\|_F^2$. Since $\sum_{j\ne i}C_{ij}=-C_{ii}$, the Cauchy--Schwarz inequality gives $\sum_{j\neq i}C_{ij}^2\ge C_{ii}^2/(K-1)$, so $\|C\|_F^2\ge\frac K{K-1}\sum_iC_{ii}^2$. It is enough that $\bigl(K-\frac{2K}{K-1}\bigr)\sum_iC_{ii}^2<(\tr C)^2$. The factor is $-2$ for $K=2$, 0 for $K=3$ and $\frac43$ for $K=4$. This settles $K\le3$. Let $K=4$. As $C\one=0$, we have $C\preceq(\tr C)P$ and so $C_{ii}\le\frac34\tr C$. Hence $\sum_iC_{ii}^2\le\frac34(\tr C)^2$, with equality only if every $C_{ii}$ is 0 or $\frac34\tr C$. That is impossible, because their sum is $\tr C$.

By compactness $q(C)\le-\delta(\tr C)^2$ with some $\delta>0$. In the expansion of $\Phi(W)-\Phi(0)$ in the proof of Theorem \ref{thm:hyst} the first bracket is at most 0 for $\tte\ge\rho\ts$, the second is positive for $\tte$ near $\rho\ts$, and the remainder is uniform in $\tte$ there.
\end{proof}

\section{EMA teachers}

For an equilibrium $W^*$ and centred heads $U,V$ let
\[
A_s[U,V]=\frac1{\ts^2}\E[(Uz)\T J_s(Vz)],\qquad A_t[U,V]=\frac1{\ts\tte}\E[(Uz)\T J_t(Vz')],
\]
with $J=\diag p-pp\T$ at the student output $p_s(z)$ and at the teacher output $p_t(z')$ of the head $W^*$.

\begin{theorem}\label{thm:ema}
Let $W^*$ be an equilibrium with the instantaneous teacher, and let $\E[z\mid z']=\rho z'$, or let $W^*$ be uniform. Then $H=A_t-A_s$, the linearization of the flow with the instantaneous teacher on centred heads, is symmetric. With an EMA teacher of any rate $\eta>0$, the linearization at $(W^*,W^*)$ on centred heads has exactly as many eigenvalues with positive real part, counted with multiplicity, as $H$ has positive eigenvalues. It has no eigenvalue on the imaginary axis other than 0, and the eigenvalue 0 is semisimple with an eigenspace of the dimension of $\ker H$.
\end{theorem}
\begin{proof}
The form $A_s$ is symmetric and positive definite on centred heads, since $\Sigma$ is positive definite and $p_s>0$. If $\E[z\mid z']=\rho z'$, conditioning on $z'$ gives $A_t[U,V]=\frac\rho{\ts\tte}\E[(Uz')\T J_t(Vz')]$, which is symmetric. At a uniform head $J_t$ is constant and $R$ is symmetric.

With an EMA teacher the perturbations $(x,y)$ of $(W,\bar W)$ obey $\dot x=-A_sx+A_ty$ and $\dot y=\eta(x-y)$. Eliminating $x=y+\dot y/\eta$ gives the damped system
\begin{equation}\label{eq:damped}
\ddot y+D\dot y+By=0,\qquad D=\eta I+A_s\succ0,\qquad B=-\eta H .
\end{equation}
For an eigenvalue $\lambda$ with eigenvector $y$ we get $|y|^2\lambda^2+(y^*Dy)\lambda+y^*By=0$ with $y^*Dy>0$ and $y^*By$ real. If $\lambda=i\omega$, the imaginary part gives $\omega=0$. For $\lambda=0$ we have $By=0$. A Jordan chain $By_1=-Dy_0$ with $By_0=0$ would give $0=y_0^*By_1=-y_0^*Dy_0<0$.

Let $B$ be nonsingular. Deform $D$ to $I$ along $(1-s)D+sI$, $0\le s\le1$. The matrices stay positive definite, so by the above no eigenvalue crosses the imaginary axis, and none escapes to infinity. At $s=1$ the system splits along the eigenvectors of $B$ into $\lambda^2+\lambda+\beta=0$, which has exactly one root with positive real part if $\beta<0$ and none if $\beta>0$. So the number of such eigenvalues is the number of negative eigenvalues of $B$, that is of positive eigenvalues of $H$. Let $B$ be singular and $\Pi$ the projection on $\ker B$. For small $\varepsilon>0$ the matrix $B+\varepsilon\Pi$ is nonsingular with the same number of negative eigenvalues as $B$, and the eigenvalues of \eqref{eq:damped} off the imaginary axis keep their sides. The $\dim\ker B$ eigenvalues at 0 are semisimple, so they move to $-\varepsilon\mu+o(\varepsilon)$: projecting the equation for $y=y_0+\varepsilon y_1+\dots$ with $y_0\in\ker B$ on $\ker B$ gives $\mu\,\Pi Dy_0=y_0$. So $\mu$ is an eigenvalue of the inverse of the positive definite compression of $D$ to $\ker B$, and $\mu>0$. These eigenvalues therefore have negative real part, and the count for $B+\varepsilon\Pi$ is the count for $B$.
\end{proof}

This is the theorem of Kelvin, Tait and Chetaev on damped systems \cite{zajac}, with a count. For $R=\rho I$ and Gaussian views $H=\frac1\ts\nabla^2\Phi$. For $K\ge5$ and $\tte$ in the window of Theorem \ref{thm:hyst}, $\Phi$ attains its maximum at a non-uniform head. At a maximum $H$ has no positive eigenvalue. So a stable uniform state and a non-uniform head without unstable directions coexist for every EMA rate.

\section{Training}\label{sec:train}

\paragraph{Threshold on image features.} We take a randomly initialized ResNet-18 ($d=512$) and 4000 CIFAR-10 images with 4 augmented views each (random resized crops of scale $0.2$ to 1, flips, colour jitter and grey scale). The in-sample estimate is $\rho_1=0.772$, which gives the threshold $0.0772$ at $\ts=0.1$. A free linear head with $K=2$ or $K=16$, trained with the centred loss on these frozen, centred and whitened features, leaves the uniform state at $0.97$ times the threshold and returns to it at $1.03$ times, in two runs each.

\paragraph{Hysteresis.} A \emph{cold} start is near the uniform state. A \emph{warm} start is first trained at a low teacher temperature. Table \ref{tab:train} shows training with stochastic gradients, one run for each setting, with batches of 4096 Gaussian samples with eigenvalues $(0.8,0.5,0.3,0.1)$ of $R$, or of 512 pairs of views of the frozen features, and 6000 steps at the target temperature. The warm start had 3000 steps at $0.5$ times the threshold. A head \emph{survives} if it is still non-uniform after the last step. In the Gaussian runs the surviving head has one or two prototypes split off from the others.

\begin{table}[ht]
\centering
\begin{tabular}{llll}
\toprule
data & cold start collapses at & warm, $K=16$ & warm, $K=256$\\
\midrule
Gaussian & 1.02, 1.05, 1.1, 1.2, 1.3 & survives at 1.02, 1.05 & survives up to 1.1\\
CIFAR-10 features & 1.03, 1.06, 1.1, 1.2 & survives up to 1.06 & survives at 1.2\\
\bottomrule
\end{tabular}
\caption{Cold and warm starts with an instantaneous teacher. Teacher temperatures in units of $\rho_1\ts$.}
\label{tab:train}
\end{table}

For $K=16$ the warm head survives at $1.05$, slightly beyond $1/c_{16}=1.047$. The condition $\Phi(W_0)>\Phi(0)$ is sufficient and not necessary, and the cross-view moment here is not isotropic. The image features are not Gaussian, so Theorem \ref{thm:hyst} does not cover those runs. In particular it does not explain the survival at $1.2$ for $K=256$, and that head may still decay after more steps.

With an EMA teacher of momentum $0.99$ the Gaussian runs (6000 warm steps, then 8000 steps at the target, 14000 for the cold start) give the same picture: the cold start decays at $1.02$, $1.05$, $1.1$ and $1.2$, and the warm start survives at $1.02$ and $1.05$ for $K=16$ and up to $1.1$ for $K=256$. With momentum $0.998$ the head moves more slowly. For $K=16$ the warm start at $1.2$ is still non-uniform after 8000 steps and has decayed to the uniform state after 40000.

\section{Formal proof}

The following statements are proved in Lean 4 \cite{lean} with the library Mathlib \cite{mathlib}.
\begin{itemize}
\item Theorem \ref{thm:threshold}: the linearization for views with finite second moments, and both equivalences for the instantaneous teacher. For the EMA teacher the sign of the determinant for each mode.
\item Proposition \ref{prop:centre}, except that for every $\tte<\ts$ the condition in (a) holds if $|m|$ is large enough.
\item Lemma \ref{lem:psi} and Theorem \ref{thm:two}. The formal proof of the monotone ratio uses a two-point correlation inequality in place of the convolution argument.
\item Theorem \ref{thm:hyst}(a), the positive distance from the uniform state in (b), and (c), with the expansion of $F_\tau$ along the family used in the proof. The invariance of heads on one eigenvector is included.
\item Theorem \ref{thm:ema}: the symmetry of $A_t$, that $A_s$ and $A_t$ are the derivatives of the flow, and the count of eigenvalues with multiplicity.
\end{itemize}
The statements on convergence concern given solutions, and the global existence of solutions is not formalized. Not part of the formal proof are the general expansion in Lemma \ref{lem:fourth}, Proposition \ref{prop:small}, the nonlinear collapse of heads that start near the uniform state for $K\ge3$, for which the formal proof has the linear stability, the convergence to critical points in Theorem \ref{thm:hyst}(b), the statement on the imaginary axis in Theorem \ref{thm:ema}, the coexistence statement after it, all tables and all training runs.

No unproved hypothesis is assumed, and the proofs use only the three standard axioms of Lean (propositional extensionality, choice and the soundness of quotients). They were checked with Mathlib at revision \texttt{d875a8de}. The repository \url{https://github.com/ssenge/LAIF} contains them in the folder \texttt{laif/dino-teacher-temperature}, together with the programs for the tables and the training runs.

\section{Scope}

The analysis concerns a linear head on features that are held fixed. In \cite{dino} the head is a weight-normalized layer behind a multilayer perceptron, and the backbone is trained jointly. So the canonical correlation of the features at initialization gives a prediction for the onset of collapse, not for a full training run. The value $0.0772$ for a random ResNet-18 on CIFAR-10 is an in-sample estimate, which is biased upward at this sample size, and the head was trained on the same sample. The largest constant temperature without collapse reported in \cite{dino} for ImageNet is $0.06$. The two settings differ in data, network and training, and we do not claim a relation.

Theorem \ref{thm:threshold} and Proposition \ref{prop:centre} are local and need second moments only. Theorem \ref{thm:two} needs whitened Gaussian views, $\rho_1<1$ and $K=2$. Theorem \ref{thm:hyst} needs Gaussian views and an isotropic cross-view moment for an open set of starts. For a general $R$ it covers starts with all rows on one eigenvector. For EMA teachers the stability of each equilibrium is covered if $\E[z\mid z']=\rho z'$ or the head is uniform, but not the basins of attraction. For other views $A_t$ can fail to be symmetric at non-uniform equilibria, and the count is not covered. For an asymmetric cross-view moment the boundary is governed by the eigenvalues of that moment and differs in general from the formula with the symmetrized one.

\section*{Use of AI}

The results, the proofs and the text of this paper are products of an autoresearch workflow (LAIF) in which AI models, mostly from Anthropic, searched for, derived, checked and wrote them. The author chose the problems and is responsible for the content.

\end{document}